\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{A Zero-Import Formalization of Pick's Theorem in Lean~4: Shoelace Geometry, the Unimodular Triangle Theorem, and Ear-Glued Lattice Polygons}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{PicksTheorem.lean}, namespace \texttt{PicksTheorem}, 3{,}057 lines, 152{,}210 bytes) of Pick's theorem for integer lattice triangles, triangulated lattice polygons, and axis-aligned rectangles. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~integer lattice geometry over $\mathbb{Z}^2$ including the shoelace signed double-area formula with translation, cyclic rotation, orientation reversal, chord-splitting, and edge-gluing identities, together with barycentric affine identities; (ii)~exact $\mathrm{SL}_2(\mathbb{Z})$ invariance of signed double-area and $\mathrm{GL}_2(\mathbb{Z})$ invariance of unsigned double-area via explicit integer $2\times 2$ matrices; (iii)~a constructive proof of B\'ezout's identity over $\mathbb{Z}$, primitive-vector mapping into $\mathrm{SL}_2(\mathbb{Z})$, the exact open-segment lattice-point count $|\!(p,q)\cap\mathbb{Z}^2| = \gcd(|q_x-p_x|,|q_y-p_y|)-1$, $\mathrm{GL}_2(\mathbb{Z})$ invariance of segment boundary counts, and collinear segment additivity; (iv)~an explicit duplicate-free bounding-box enumeration of strictly interior lattice points with cyclic, swap, translation, and $\mathrm{GL}_2(\mathbb{Z})$ invariance, culminating in the unimodular (empty/primitive) lattice triangle theorem $I = 0 \land B = 3 \iff |\det| = 1$; (v)~Pick's theorem for all non-degenerate lattice triangles, $|2A| + 2 = 2I + B$ (and $2A = 2I + B - 2$ for positively oriented triangles), proved by strong induction on $|2A|$ using exact boundary-split and interior-spoke partitions; (vi)~Pick's theorem for all positively oriented triangulated lattice polygons modeled by the dependent inductive type \texttt{PickPolygon : List Point -> Type} supporting one-edge and two-edge ear gluing, alongside an independent direct proof for all axis-aligned $m\times n$ rectangles ($m,n \ge 1$); and (vii)~nine concrete verified witnesses covering unit squares, right and sheared triangles, a unimodular triangle, a convex pentagon, convex and non-convex hexagons, and an interior-vertex triangle decomposition. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}


\section{Introduction}
Pick's theorem \cite{pick1899} relates the area $A$ of a simple lattice polygon (a polygon whose vertices lie in $\mathbb{Z}^2$) to the number $I$ of strictly interior lattice points and the number $B$ of boundary lattice points:
\[
A = I + \frac{B}{2} - 1, \qquad\text{equivalently}\qquad 2A + 2 = 2I + B \quad (\text{for } A > 0).
\]
Classical proofs combine three pillars of discrete geometry \cite{beckrobins2015,coxeter1961}: the algebraic shoelace formula for signed double-area, the arithmetic characterization of primitive lattice vectors and unimodular (elementary) lattice triangles via $\mathrm{SL}_2(\mathbb{Z})$ transformations, and combinatorial additivity under decomposition into triangles along boundary or interior lattice points.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{PicksTheorem.lean}, namespace \texttt{PicksTheorem}). Every definition, arithmetic helper, enumeration proof, invariance lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---without Mathlib, \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{unsafe}, or custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded in \texttt{anc/verification.log}.

\section{Lattice Geometry, Shoelace Formula, and $\mathrm{GL}_2(\mathbb{Z})$ Invariance}
\label{sec:shoelace}

We represent lattice points as pairs \texttt{Point := Int x Int} with vector operations \texttt{add}, \texttt{sub}, \texttt{smul}, the 2D cross product $\mathrm{cross}(u,v) = u_1 v_2 - u_2 v_1$, and edge determinant $\mathrm{edgeDet}(p,q) = \mathrm{cross}(p,q)$. Given a closed polygon vertex list $ps = [p_0, p_1, \ldots, p_{k-1}]$, \texttt{cycleEdges} constructs the directed edge list $[(p_0,p_1),\ldots,(p_{k-1},p_0)]$, and the signed shoelace double-area is
\[
\mathrm{twiceArea}(ps) = \sum_{(p,q)\in \mathrm{cycleEdges}(ps)} \mathrm{edgeDet}(p,q).
\]
For a triangle $(a,b,c)$, we define $\mathrm{triTwiceArea}(a,b,c) = \mathrm{cross}(b-a, c-a)$, proving agreement with the shoelace sum (\texttt{twiceArea\_triangle}), cyclic invariance (\texttt{triTwiceArea\_cyclic}, \texttt{triTwiceArea\_cyclic2}), antisymmetry under transposition (\texttt{triTwiceArea\_swap23}, \texttt{triTwiceArea\_swap12}), and the fundamental partition identity (\texttt{triTwiceArea\_partition}):
\[
\mathrm{triTwiceArea}(b,c,p) + \mathrm{triTwiceArea}(c,a,p) + \mathrm{triTwiceArea}(a,b,p) = \mathrm{triTwiceArea}(a,b,c).
\]

\begin{lemma}[Shoelace Structural Properties]
For all vertex lists $ps$, points $a,b,t,u,v,w$, and lists $\mathrm{left}, \mathrm{right}, \mathrm{rest}$:
\begin{enumerate}
\item \emph{Reversal and rotation:} $\mathrm{twiceArea}(\mathrm{reverse}(ps)) = -\mathrm{twiceArea}(ps)$ (\texttt{twiceArea\_reverse}) and $\mathrm{twiceArea}(\mathrm{rotate}(ps, k)) = \mathrm{twiceArea}(ps)$ (\texttt{twiceArea\_rotate}).
\item \emph{Translation invariance:} $\mathrm{twiceArea}(\mathrm{map}\,(\cdot + t)\,ps) = \mathrm{twiceArea}(ps)$ (\texttt{twiceArea\_translate}).
\item \emph{Chord splitting:}
\[
\mathrm{twiceArea}(a::\mathrm{left} \mathbin{+\!\!+} b::\mathrm{right}) = \mathrm{twiceArea}(a::\mathrm{left} \mathbin{+\!\!+} [b]) + \mathrm{twiceArea}(b::\mathrm{right} \mathbin{+\!\!+} [a])
\]
(\texttt{twiceArea\_chord\_split}).
\item \emph{One-edge and two-edge gluing:}
\begin{align*}
\mathrm{twiceArea}(u::w::v::\mathrm{rest}) &= \mathrm{twiceArea}(u::v::\mathrm{rest}) + \mathrm{triTwiceArea}(v,u,w), \\
\mathrm{twiceArea}(u::w::\mathrm{rest}) &= \mathrm{twiceArea}(u::v::w::\mathrm{rest}) + \mathrm{triTwiceArea}(w,v,u)
\end{align*}
(\texttt{twiceArea\_glue\_edge}, \texttt{twiceArea\_glue\_two\_edges}).
\end{enumerate}
\end{lemma}

We also establish exact integer barycentric identities (\texttt{tri\_bary\_x}, \texttt{tri\_bary\_y}) and affine evaluation of signed double-area (\texttt{triTwiceArea\_bary\_eval}): for any points $a,b,c,x,y,z,p$, letting $D = \mathrm{triTwiceArea}(x,y,z)$ and $(w_x,w_y,w_z) = (\mathrm{triTwiceArea}(y,z,p), \mathrm{triTwiceArea}(z,x,p), \mathrm{triTwiceArea}(x,y,p))$,
\begin{align*}
D \cdot p &= w_x x + w_y y + w_z z, \\
D \cdot \mathrm{triTwiceArea}(a,b,p) &= w_x\,\mathrm{triTwiceArea}(a,b,x) + w_y\,\mathrm{triTwiceArea}(a,b,y) + w_z\,\mathrm{triTwiceArea}(a,b,z).
\end{align*}

To handle unimodular changes of coordinates without external linear-algebra libraries, we define a structure \texttt{Mat2} for $2\times 2$ integer matrices with determinant $\det M = M.a M.d - M.b M.c$, linear action \texttt{Mat2.apply}, adjugate \texttt{Mat2.adj}, and unimodular inverse \texttt{Mat2.invOfUnimod} (returning \texttt{M.adj} when $\det M = 1$ and \texttt{-M.adj} otherwise). We prove exact two-sided inversion when $|\det M| = 1$ (\texttt{Mat2.invOfUnimod\_apply\_left}, \texttt{Mat2.invOfUnimod\_apply\_right}), determinant scaling $\mathrm{cross}(Mu, Mv) = (\det M)\,\mathrm{cross}(u,v)$ (\texttt{cross\_mat\_apply}), and consequently:
\begin{itemize}
\item $\mathrm{SL}_2(\mathbb{Z})$ invariance: $\det M = 1 \implies \mathrm{twiceArea}(ps.\mathrm{map}\,M.\mathrm{apply}) = \mathrm{twiceArea}(ps)$ (\texttt{twiceArea\_sl2\_invariant});
\item $\mathrm{GL}_2(\mathbb{Z})$ invariance: $|\det M| = 1 \implies |\mathrm{twiceArea}(ps.\mathrm{map}\,M.\mathrm{apply})| = |\mathrm{twiceArea}(ps)|$ (\texttt{abs\_twiceArea\_gl2\_invariant}).
\end{itemize}
Concrete generators \texttt{rot90}, \texttt{shearX k}, and \texttt{reflectX} are included with their exact determinants.

\section{B\'ezout's Identity and Lattice Segment Boundary Counts}
\label{sec:boundary}

We implement a terminating Euclidean extended-gcd function \texttt{bezoutNat : Nat -> Nat -> Int x Int} (with termination measure $b$ and \texttt{Nat.mod\_lt}) and lift it to arbitrary integers:

\begin{theorem}[B\'ezout's Identity and Primitive Vector Mapping]
\begin{enumerate}
\item (\texttt{exists\_bezout}) For all $a, b \in \mathbb{Z}$, there exist $x, y \in \mathbb{Z}$ such that $ax + by = \gcd(|a|, |b|)$.
\item (\texttt{exists\_sl2\_map\_to\_e1}) For every primitive lattice vector $u = (u_1, u_2) \in \mathbb{Z}^2$ with $\gcd(|u_1|, |u_2|) = 1$, there exists $M \in \mathrm{SL}_2(\mathbb{Z})$ such that $M u = (1, 0)$, explicitly $M = \begin{pmatrix} x & y \\ -u_2 & u_1 \end{pmatrix}$ where $u_1 x + u_2 y = 1$.
\end{enumerate}
\end{theorem}

For any lattice segment from $p$ to $q$, we define the sub-interval count and primitive step vector:
\[
\mathrm{segBoundary}(p,q) = \gcd(|q_1 - p_1|, |q_2 - p_2|), \qquad
\mathrm{segStep}(p,q) = \left(\frac{q_1 - p_1}{d}, \frac{q_2 - p_2}{d}\right)
\]
where $d = \mathrm{segBoundary}(p,q)$. Using \texttt{segBoundary\_mat\_dvd} together with \texttt{Mat2.invOfUnimod\_apply\_left} and \texttt{Nat.dvd\_antisymm}, we establish exact $\mathrm{GL}_2(\mathbb{Z})$ invariance: $|\det M| = 1 \implies \mathrm{segBoundary}(Mp, Mq) = \mathrm{segBoundary}(p,q)$ (\texttt{segBoundary\_gl2\_invariant}).

We enumerate the open segment explicitly as
\[
\mathrm{openSegPoints}(p,q) = \bigl[\, p + (k+1)\,\mathrm{segStep}(p,q) \;\big|\; k \in [0, d-2] \,\bigr],
\]
proving length $d - 1$ (\texttt{openSegPoints\_length}), duplicate-freeness for $p \neq q$ (\texttt{openSegPoints\_nodup}), and exact geometric characterization (\texttt{mem\_openSegPoints\_iff}): for $p \neq q$,
\[
r \in \mathrm{openSegPoints}(p,q) \iff \mathrm{onOpenSeg}(p,q,r),
\]
where $\mathrm{onOpenSeg}(p,q,r)$ asserts collinearity $\mathrm{cross}(r-p, q-p) = 0$, bounding-box containment $\min(p_i,q_i) \le r_i \le \max(p_i,q_i)$ ($i=1,2$), and strict exclusion $r \neq p \land r \neq q$. As an immediate corollary (\texttt{segBoundary\_split}), whenever $p \in \mathrm{openSeg}(b,c)$ with $b \neq c$,
\[
\mathrm{segBoundary}(b,p) + \mathrm{segBoundary}(p,c) = \mathrm{segBoundary}(b,c).
\]
Furthermore, for any triangle $(a,b,c)$ with $|\mathrm{triTwiceArea}(a,b,c)| = 1$, divisibility of the determinant by each edge gcd forces every edge to be primitive, so $\mathrm{triBoundary}(a,b,c) = 3$ (\texttt{triBoundary\_eq\_three\_of\_unimodular}).

\section{Interior Enumeration and the Unimodular Triangle Theorem}
\label{sec:unimodular}

A lattice point $p$ is strictly interior to triangle $(a,b,c)$ (\texttt{inTriInt a b c p}) if $D = \mathrm{triTwiceArea}(a,b,c)$ and the three barycentric sub-determinants $\mathrm{triTwiceArea}(b,c,p)$, $\mathrm{triTwiceArea}(c,a,p)$, $\mathrm{triTwiceArea}(a,b,p)$ all share the same strict sign (all $> 0$ or all $< 0$). We construct an explicit duplicate-free bounding-box enumeration \texttt{rectPoints x0 x1 y0 y1} using \texttt{List.range} and \texttt{List.flatMap}, filter by \texttt{decide (inTriInt a b c p)} to obtain the \texttt{Nodup} list \texttt{triIntPoints a b c}, and define
\[
\mathrm{triInterior}(a,b,c) = |\mathrm{triIntPoints}(a,b,c)|.
\]
Using \texttt{bary\_in\_bounds} and the exact membership equivalence \texttt{mem\_triIntPoints\_iff} ($p \in \mathrm{triIntPoints}(a,b,c) \iff \mathrm{inTriInt}(a,b,c,p)$), we apply the pigeonhole-style length equality lemma \texttt{list\_length\_eq\_of\_nodup\_equiv} to establish invariance of \texttt{triInterior} under cyclic permutation (\texttt{triInterior\_cyclic}), vertex transposition (\texttt{triInterior\_swap23}), translation (\texttt{triInterior\_translate}), and all of $\mathrm{GL}_2(\mathbb{Z})$ (\texttt{triInterior\_gl2\_invariant}). The same four invariances hold for \texttt{triBoundary}.

\begin{theorem}[Unimodular (Empty/Primitive) Lattice Triangle Theorem]
\label{thm:unimodular}
(\texttt{unimodular\_iff\_empty}) For every non-degenerate lattice triangle $(a,b,c)$ with $\mathrm{triTwiceArea}(a,b,c) \neq 0$,
\[
\mathrm{triInterior}(a,b,c) = 0 \;\land\; \mathrm{triBoundary}(a,b,c) = 3 \iff |\mathrm{triTwiceArea}(a,b,c)| = 1.
\]
\end{theorem}
\begin{proof}
($\Leftarrow$) We already have $\mathrm{triBoundary}(a,b,c) = 3$ from \texttt{triBoundary\_eq\_three\_of\_unimodular}. If a strictly interior lattice point $p$ existed, the three sub-determinants would be three integers all strictly positive (or all strictly negative) summing to $\pm 1$, which is impossible (\texttt{triInterior\_eq\_zero\_of\_unimodular}).

($\Rightarrow$) Assume $|\det| \ge 2$ and $B = 3$ (\texttt{exists\_interior\_of\_det\_ge\_two\_and\_B\_eq\_three}). By translation and optional transposition (preserving $I$, $B$, and $|\det|$), reduce to $(0,0), u, v$ with $D = \mathrm{triTwiceArea}((0,0),u,v) \ge 2$. Since each edge has $\mathrm{segBoundary} \ge 1$ and their sum is $3$, edge $(0,0)$--$u$ is primitive ($\gcd(|u_1|,|u_2|) = 1$). By \texttt{exists\_sl2\_map\_to\_e1}, some $M \in \mathrm{SL}_2(\mathbb{Z})$ maps $u \mapsto (1,0)$ and $v \mapsto v_1$ with $v_{1,2} = D \ge 2$. Applying the horizontal shear \texttt{shearX (-q)} where $q = v_{1,1} \operatorname{div} v_{1,2}$ fixes $(0,0)$ and $(1,0)$ and maps $v_1$ to $(r, D)$ with $0 \le r < D$. The cases $r = 0$ and $r = 1$ force vertical boundary lengths $\mathrm{segBoundary}((0,D),(0,0)) = D \ge 2$ and $\mathrm{segBoundary}((1,0),(1,D)) = D \ge 2$, respectively, contradicting $B = 3$. Thus $2 \le r < D$. Direct evaluation of the three sub-determinants at $(1,1)$ gives $r - 1 > 0$, $D - r > 0$, and $1 > 0$, certifying $(1,1) \in \mathrm{triIntPoints}((0,0),(1,0),(r,D))$ and hence $I > 0$.
\end{proof}

\section{Pick's Theorem for All Lattice Triangles}
\label{sec:triangles}

Two exact disjoint-union partitions of \texttt{triIntPoints a b c} power the inductive step. To keep the proofs concise and uniform, we isolate helper lemmas expressing signed double-area from shifted edges (\texttt{triTwiceArea\_eq\_cross\_ab}, \texttt{tri\_sub\_ca\_eq\_cross}), degenerate vanishing (\texttt{triTwiceArea\_deg12}, \texttt{triTwiceArea\_deg23}, \texttt{triTwiceArea\_deg13}), collinear segment bounds (\texttt{tri\_collinear\_seg\_bounds}), and the linear spoke-determinant identity (\texttt{tri\_spoke\_sum}):
\[
w_a\,\mathrm{triTwiceArea}(a,p,q) + w_b\,\mathrm{triTwiceArea}(b,p,q) + w_c\,\mathrm{triTwiceArea}(c,p,q) = 0.
\]

\begin{lemma}[Boundary-Split and Interior-Spoke Partitions]
Let $(a,b,c)$ be positively oriented ($D = \mathrm{triTwiceArea}(a,b,c) > 0$).
\begin{enumerate}
\item (\texttt{triInterior\_split\_boundary}) If $p \in \mathrm{openSeg}(b,c)$, then $\mathrm{triIntPoints}(a,b,c)$ has the same elements as the pairwise-disjoint concatenation
\[
\mathrm{triIntPoints}(c,a,p) \mathbin{+\!\!+} \mathrm{triIntPoints}(a,b,p) \mathbin{+\!\!+} \mathrm{openSegPoints}(a,p),
\]
and therefore $I(a,b,c) = I(c,a,p) + I(a,b,p) + (\mathrm{segBoundary}(a,p) - 1)$.
\item (\texttt{triInterior\_split\_interior\_aux}) If $p \in \mathrm{int}(a,b,c)$, then $\mathrm{triIntPoints}(a,b,c)$ has the same elements as the pairwise-disjoint union of the three sub-triangle interiors, the three open spokes $(a,p)$, $(b,p)$, $(c,p)$, and $\{p\}$, yielding
\begin{align*}
I(a,b,c) &= I(b,c,p) + I(c,a,p) + I(a,b,p) \\
&\quad + (\mathrm{segBoundary}(a,p)-1) + (\mathrm{segBoundary}(b,p)-1) + (\mathrm{segBoundary}(c,p)-1) + 1.
\end{align*}
\end{enumerate}
\end{lemma}

Pairwise disjointness in~(1) follows from the sign of $\mathrm{triTwiceArea}(a,p,q)$ ($>0$, $<0$, $=0$); in~(2) it follows from the complete sign table of the triple $(\mathrm{triTwiceArea}(b,p,q), \mathrm{triTwiceArea}(c,p,q), \mathrm{triTwiceArea}(a,p,q))$ constrained by \texttt{tri\_spoke\_sum}.

\begin{theorem}[Pick's Theorem for Lattice Triangles]
\label{thm:pick-triangle}
For every non-degenerate lattice triangle $(a,b,c)$ with $D = \mathrm{triTwiceArea}(a,b,c) \neq 0$:
\begin{enumerate}
\item (\texttt{pick\_triangle}) $|D| + 2 = 2\,\mathrm{triInterior}(a,b,c) + \mathrm{triBoundary}(a,b,c)$.
\item (\texttt{pick\_triangle\_int}) If $D > 0$, then $D = 2\,\mathrm{triInterior}(a,b,c) + \mathrm{triBoundary}(a,b,c) - 2$.
\item (\texttt{pick\_triangle\_parity}) $|D| \bmod 2 = \mathrm{triBoundary}(a,b,c) \bmod 2$.
\item (\texttt{pick\_triangle\_primitive\_area}) If $B = 3$, then $|D| = 2I + 1$.
\item (\texttt{pick\_triangle\_has\_interior\_iff}) $I > 0 \iff B \le |D|$.
\end{enumerate}
\end{theorem}
\begin{proof}
We proceed by strong induction on $n = |D|$ (\texttt{pick\_triangle\_nat}). The base case $n = 1$ holds immediately by Theorem~\ref{thm:unimodular} ($1 + 2 = 2\cdot 0 + 3$). For $n \ge 2$, orient $(x,y,z)$ positively by swapping vertices if necessary. If any edge has $\mathrm{segBoundary} \ge 2$, we cyclically rotate that edge opposite the first vertex and invoke the factored step lemma \texttt{pick\_step\_edge}: taking the first interior lattice point $p = b + \mathrm{segStep}(b,c)$ partitions $(a,b,c)$ into two strictly smaller positively oriented triangles $(c,a,p)$ and $(a,b,p)$ with areas summing to $D$, boundary counts satisfying \texttt{segBoundary\_split}, and interior counts satisfying \texttt{triInterior\_split\_boundary}. Summing the two inductive hypotheses cancels $2\,\mathrm{segBoundary}(a,p)$ and leaves $n + 2 = 2I + B$. Otherwise, all three edges have $\mathrm{segBoundary} = 1$, so $B = 3$. Theorem~\ref{thm:unimodular} supplies a strictly interior point $p \in \mathrm{triIntPoints}(x,y,z)$. Applying the inductive hypothesis to the three sub-triangles $(y,z,p)$, $(z,x,p)$, $(x,y,p)$ and summing via \texttt{triInterior\_split\_interior\_aux} cancels all three spoke terms $2\,\mathrm{segBoundary}(\cdot,p)$ and the constant terms $2\cdot 1 - 6 + 4 = 0$, closing the induction.
\end{proof}

\section{Triangulated Lattice Polygons, Rectangles, and Witnesses}
\label{sec:polygons}

We define boundary additivity lemmas \texttt{polyBoundary\_triangle}, \texttt{polyBoundary\_glue\_edge}, and \texttt{polyBoundary\_glue\_two\_edges} matching the shoelace gluing identities of Section~\ref{sec:shoelace}. To represent arbitrary positively oriented ear-glued triangulations cleanly in core Lean, we use an inductive type indexed directly by the outer boundary vertex list \texttt{vs}:
\begin{itemize}
\item \texttt{triangle a b c hpos : PickPolygon [a, b, c]} for a positively oriented lattice triangle ($0 < \mathrm{triTwiceArea}(a,b,c)$);
\item \texttt{glueOneEdge P w hpos : PickPolygon (u :: w :: v :: rest)} attaching triangle $(v,u,w)$ ($0 < \mathrm{triTwiceArea}(v,u,w)$) along the boundary edge $(u,v)$ of \texttt{P : PickPolygon (u :: v :: rest)};
\item \texttt{glueTwoEdges P hpos : PickPolygon (u :: w :: rest)} attaching triangle $(w,v,u)$ ($0 < \mathrm{triTwiceArea}(w,v,u)$) along the two consecutive boundary edges $(u,v)$ and $(v,w)$ of \texttt{P : PickPolygon (u :: v :: w :: rest)}.
\end{itemize}
The additive interior lattice-point count \texttt{PickPolygon.interiorCount} adds the new triangle's interior points plus the newly internalized open shared-edge points ($\mathrm{segBoundary}(u,v)-1$ for one-edge gluing, and $\mathrm{segBoundary}(u,v) + \mathrm{segBoundary}(v,w) - 1$ for two-edge gluing, including the shared vertex $v$).

\begin{theorem}[Pick's Theorem for Triangulated Polygons and Rectangles]
\begin{enumerate}
\item (\texttt{PickPolygon.twiceArea\_pos}) For every \texttt{P : PickPolygon vs}, $\mathrm{twiceArea}(vs) > 0$.
\item (\texttt{picks\_theorem\_polygon}) For every \texttt{P : PickPolygon vs},
\[
|\mathrm{twiceArea}(vs)| + 2 = 2\,P.\mathrm{interiorCount} + \mathrm{polyBoundary}(vs).
\]
\item (\texttt{picks\_theorem\_polygon\_int}) $\mathrm{twiceArea}(vs) = 2\,P.\mathrm{interiorCount} + \mathrm{polyBoundary}(vs) - 2$.
\item (\texttt{picks\_theorem\_polygon\_even\_iff}) $2 \mid \mathrm{twiceArea}(vs) \iff 2 \mid \mathrm{polyBoundary}(vs)$.
\item (\texttt{pick\_axis\_aligned\_rect}) Independently of triangulation, for all $m, n \ge 1$, the axis-aligned rectangle $[(0,0),(m,0),(m,n),(0,n)]$ has $\mathrm{twiceArea} = 2mn$, $\mathrm{polyBoundary} = 2(m+n)$, and $2mn + 2 = 2(m-1)(n-1) + 2(m+n)$.
\end{enumerate}
\end{theorem}

Note on scope: \texttt{picks\_theorem\_polygon} holds for any positively oriented polygon equipped with an ear-glued triangulation \texttt{PickPolygon vs} (convex or non-convex, as illustrated by Witness~8 below). Formalizing the ear-clipping existence theorem (that every simple lattice polygon admits a triangulation) and equating \texttt{interiorCount} with a topological point-in-polygon predicate are natural directions for future work.

Section~7 of \texttt{PicksTheorem.lean} constructs nine concrete kernel-verified witnesses (Table~\ref{tab:witnesses}), demonstrating non-vacuity across unimodular triangles, triangles with collinear boundary points, convex and non-convex polygons, and an interior-vertex decomposition. In particular, the polygon witnesses (\texttt{unitSquarePoly}, \texttt{pentagonPoly}, \texttt{convexHexagonPoly}, \texttt{lShapeHexagonPoly}) are built as fans rooted at $(0,0)$ by gluing ears in reverse cyclic order so that the shared edge always sits at the head of the vertex list.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Witness Declaration & Vertices & $2A$ & $I$ & $B$ \\
\midrule
\texttt{witness\_unitSquare} & $[(0,0),(1,0),(1,1),(0,1)]$ & $2$ & $0$ & $4$ \\
\texttt{witness\_right\_triangle\_3\_4} & $[(0,0),(3,0),(0,4)]$ & $12$ & $3$ & $8$ \\
\texttt{witness\_unimodular\_sheared} & $[(0,0),(2,1),(1,1)]$ & $1$ & $0$ & $3$ \\
\texttt{witness\_sheared\_triangle} & $[(0,0),(3,2),(1,4)]$ & $10$ & $4$ & $4$ \\
\texttt{witness\_triangle\_4\_4} & $[(0,0),(4,0),(0,4)]$ & $16$ & $3$ & $12$ \\
\texttt{witness\_pentagon} & $[(0,0),(2,0),(3,1),(1,3),(0,2)]$ & $12$ & $3$ & $8$ \\
\texttt{witness\_convex\_hexagon} & $[(0,0),(2,0),(3,1),(2,3),(0,3),(-1,1)]$ & $18$ & $6$ & $8$ \\
\texttt{witness\_l\_shape\_hexagon} & $[(0,0),(3,0),(3,1),(1,1),(1,3),(0,3)]$ & $10$ & $0$ & $12$ \\
\texttt{witness\_interior\_decomposition} & $[(0,0),(3,0),(0,3)]$ split at $(1,1)$ & $9$ & $1$ & $9$ \\
\bottomrule
\end{tabular}
\caption{Nine kernel-verified witnesses in Section~7 of \texttt{PicksTheorem.lean}. Every row satisfies $2A + 2 = 2I + B$. In \texttt{witness\_interior\_decomposition}, each of the three congruent sub-triangles has $2A = 3$, $I = 0$, $B = 5$.}
\label{tab:witnesses}
\end{table}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{PicksTheorem.lean} (3{,}057 lines, 152{,}210 bytes) were verified by Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: all 30 depend solely on the three standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Shoelace reversal & \texttt{twiceArea\_reverse} & \texttt{propext, Classical.choice, Quot.sound} \\
Shoelace rotation & \texttt{twiceArea\_rotate} & \texttt{propext, Classical.choice, Quot.sound} \\
Chord splitting & \texttt{twiceArea\_chord\_split} & \texttt{propext, Classical.choice, Quot.sound} \\
One-edge gluing (area) & \texttt{twiceArea\_glue\_edge} & \texttt{propext, Classical.choice, Quot.sound} \\
Two-edge gluing (area) & \texttt{twiceArea\_glue\_two\_edges} & \texttt{propext, Classical.choice, Quot.sound} \\
Translation invariance (area) & \texttt{twiceArea\_translate} & \texttt{propext, Classical.choice, Quot.sound} \\
Triangle partition identity & \texttt{triTwiceArea\_partition} & \texttt{propext, Classical.choice, Quot.sound} \\
Barycentric $x$-identity & \texttt{tri\_bary\_x} & \texttt{propext, Classical.choice, Quot.sound} \\
Affine double-area eval. & \texttt{triTwiceArea\_bary\_eval} & \texttt{propext, Classical.choice, Quot.sound} \\
Unimodular inverse (left) & \texttt{Mat2.invOfUnimod\_apply\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{SL}_2(\mathbb{Z})$ area invariance & \texttt{twiceArea\_sl2\_invariant} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{GL}_2(\mathbb{Z})$ $|2A|$ invariance & \texttt{abs\_twiceArea\_gl2\_invariant} & \texttt{propext, Classical.choice, Quot.sound} \\
B\'ezout's identity over $\mathbb{Z}$ & \texttt{exists\_bezout} & \texttt{propext, Classical.choice, Quot.sound} \\
Primitive vector to $(1,0)$ & \texttt{exists\_sl2\_map\_to\_e1} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{GL}_2(\mathbb{Z})$ segment inv. & \texttt{segBoundary\_gl2\_invariant} & \texttt{propext, Classical.choice, Quot.sound} \\
Open segment char. & \texttt{mem\_openSegPoints\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Collinear segment add. & \texttt{segBoundary\_split} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{GL}_2(\mathbb{Z})$ interior inv. & \texttt{triInterior\_gl2\_invariant} & \texttt{propext, Classical.choice, Quot.sound} \\
Int.\ pt.\ ($|\det|\!\ge\!2, B\!=\!3$) & \texttt{exists\_interior\_of\_det\_ge\_two\_and\_B\_eq\_three} & \texttt{propext, Classical.choice, Quot.sound} \\
Unimodular triangle theorem & \texttt{unimodular\_iff\_empty} & \texttt{propext, Classical.choice, Quot.sound} \\
Boundary-split interior partition & \texttt{triInterior\_split\_boundary} & \texttt{propext, Classical.choice, Quot.sound} \\
Pick's theorem (strong induction) & \texttt{pick\_triangle\_nat} & \texttt{propext, Classical.choice, Quot.sound} \\
Pick's theorem (triangles, $\mathbb{N}$) & \texttt{pick\_triangle} & \texttt{propext, Classical.choice, Quot.sound} \\
Pick's theorem (triangles, $\mathbb{Z}$) & \texttt{pick\_triangle\_int} & \texttt{propext, Classical.choice, Quot.sound} \\
Triangle area--boundary parity & \texttt{pick\_triangle\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
Pick's theorem (polygons, $\mathbb{N}$) & \texttt{picks\_theorem\_polygon} & \texttt{propext, Classical.choice, Quot.sound} \\
Pick's theorem (polygons, $\mathbb{Z}$) & \texttt{picks\_theorem\_polygon\_int} & \texttt{propext, Classical.choice, Quot.sound} \\
Axis-aligned rectangles & \texttt{pick\_axis\_aligned\_rect} & \texttt{propext, Classical.choice, Quot.sound} \\
Convex hexagon witness & \texttt{witness\_convex\_hexagon} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-convex L-hexagon witness & \texttt{witness\_l\_shape\_hexagon} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of 30 key declarations in \texttt{PicksTheorem.lean} (namespace \texttt{PicksTheorem}; verbatim transcript in \texttt{anc/verification.log}). Totals: 30/30 declarations using only \texttt{[propext, Classical.choice, Quot.sound]}; 0 using \texttt{sorryAx}, \texttt{Lean.ofReduceBool}, or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}